\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\RY}{\mathrm{RY}}
\newcommand{\CZ}{\mathrm{CZ}}

\title{A universal SO(8) circuit with the optimal number of CZ gates,\\through triality}
\author{Sebastian Senge\\Independent Researcher}
\date{7 November 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a three-qubit circuit of 13 CZ gates and 28 Y rotations that reaches every element of $\SO(8)$. Both counts are minimal for circuits of CZ gates and Y rotations.\\
The circuit is the brick wall circuit of [1] with the bricks after the first one taken in pairs.\\
Through triality, every three-qubit circuit of CZ gates and Y rotations acts on a half-spin representation as a product of rotations in coordinate planes of one basis: each Y rotation turns a single plane, the planes are the edges of a cube graph, and each CZ gate is a signed permutation of the basis.\\
For the paired circuit this product is a reduced word of the longest permutation along a path, and every reduced word of this kind reaches all of $\SO(8)$. The proof gives a direct compiler, with entrywise error at most $1.4 \cdot 10^{-13}$ on 235 test targets.\\
For the alternating circuit of [1] the product runs along a cycle instead. We give an exact fold point of that circuit, so its critical values contain a piece of dimension 27, and [1, Conjecture 3] does not hold for it. Numerically, the three targets that [1] could not compile with this circuit stay at positive loss, near points that are numerically fold points.\\
The SU(8) brick wall circuit of [1] also has a fold point, certified in interval arithmetic, so [1, Conjecture 3] does not hold for it either, and it has compilation targets with spurious strict local minima.
\end{abstract}

\section{Introduction}

A circuit template with $d$ parameters gives a map $F$ from a torus $\T^d$ to a group of unitaries, and the template is universal if $F$ is onto. For three qubits and real orthogonal targets, the group is $\SO(8)$, of dimension 28. With CZ gates and Y rotations, a first layer of one rotation per qubit and two rotations after each CZ gate, at least 28 parameters and 13 CZ gates are needed [1, Eq.~(A1)]. Reference [1] gives brick wall templates that meet these counts for $\SU(2^n)$, $\SO(2^n)$ and the symplectic groups, and conjectures that they are universal. Its route to a proof needs [1, Conjecture 3], that the critical values $F(C)$ of such a map have dimension at most $d - 2$. For $\SO(8)$, [1] reports that three of ten random targets could not be compiled from any start, and calls the evidence for universality less conclusive than for the other groups. A counterexample to Conjecture 3 for a circuit of 15 rotations about two-qubit strings onto $\SU(4)$ is in [2], and spurious local minima at fold points are studied in [3].

We use triality of $\SO(8)$ [4]. On a half-spin representation, the generator of a one-qubit Y rotation, which turns four planes of $\R^8$ at once, turns a single plane. So a circuit becomes a product of rotations in coordinate planes, and universality becomes a statement about words in adjacent transpositions. Our results are the following.

\begin{itemize}
\item Theorem~\ref{thm:form}: the half-spin form of three-qubit circuits of CZ gates and Y rotations, and a criterion for universality in that form.
\item Theorem~\ref{thm:univ}: a template with 13 CZ gates and 28 Y rotations, nearest neighbour connectivity, that is onto $\SO(8)$. It differs from the template of [1] only in the order of the bricks and in the qubit of the last rotation.
\item Theorem~\ref{thm:theirs}: the template of [1] has an exact fold point, so $F(C)$ contains a piece of dimension 27.
\item Theorem~\ref{thm:su8}: the SU(8) template of [1] has a fold point, certified in interval arithmetic, and spurious local minima next to it.
\item Section~\ref{sec:compile}: a direct compiler for the new template, and numerical results on the targets of [1].
\end{itemize}

\begin{table}[h]
\centering
\begin{tabular}{lccc}
\toprule
Template for $\SO(8)$ & CZ gates & Parameters & Universality \\
\midrule
Alternating brick wall [1] & 13 & 28 & conjectured in [1] \\
Paired brick wall (Theorem~\ref{thm:univ}) & 13 & 28 & proved \\
Lower bound [1, Eq.~(A1)] & 13 & 28 & \\
\bottomrule
\end{tabular}
\end{table}

\section{Setting}

Qubit 0 is the leftmost tensor factor. Strings are tensor products of $I, X, Y, Z$, and $Y_q$ is $Y$ on qubit $q$. The rotation $\RY_q(t) = e^{-itY_q/2}$ is a real orthogonal matrix, and $\CZ_{ab}$ is the diagonal matrix with entry $-1$ on the basis states where qubits $a$ and $b$ are both 1. A template is a sequence of such gates in time order with $d$ rotations, and gives
\[
F(x) = \prod_{\text{gates, later on the left}} g \in \SO(8), \qquad x \in \T^d = (\R/4\pi\mathbb{Z})^d .
\]
The template of [1] for $\SO(8)$ has three rotations $\RY_0, \RY_1, \RY_2$, then 13 bricks, alternating between the qubit pairs $(0,1)$ and $(1,2)$ and starting with $(0,1)$. A brick on $(a, b)$ is $\CZ_{ab}$ followed by $\RY_a$ and $\RY_b$, except that the last brick keeps only $\RY_0$.

The derivative matrix $J(x)$ has one column per rotation $k$. If $\RY_q$ is rotation $k$ and $V_k$ is the part of the circuit after it, then $\partial_k F = -\tfrac{i}{2} H_k F$ with $H_k = V_k Y_q V_k^T$, and column $k$ holds the coefficients $\operatorname{tr}(P H_k)/8$ of $H_k$ in the 28 strings $P$ with an odd number of $Y$. So $J$ is square, and $\ker dF(x) = \ker J(x)$. The critical set is $C = \{x : \operatorname{rank} J(x) < 28\}$. The loss of $x$ for a target $U$ is $1 - \operatorname{tr}(U^T F(x))/8$.

\paragraph{Half-spin representation.} Let $\gamma_1, \dots, \gamma_8$ be real symmetric $16 \times 16$ matrices with $\gamma_i \gamma_j = -\gamma_j \gamma_i$ for $i \ne j$ and $\gamma_i^2 = 1$. Let $S_+$ be the $+1$ eigenspace of $\gamma_1 \cdots \gamma_8$, of dimension 8. The map
\[
s(A) = \tfrac14 \sum_{i,j} A_{ij} \gamma_i \gamma_j \Big|_{S_+}
\]
from antisymmetric $8 \times 8$ matrices to antisymmetric operators on $S_+$ preserves commutators. The spin group $\Spin(8)$ has the vector representation $\rho$ onto $\SO(8)$ and the half-spin representation $\rho_+$ onto $\SO(S_+)$, with $\rho(e^{\tilde A}) = e^A$ and $\rho_+(e^{\tilde A}) = e^{s(A)}$ for the element $\tilde A$ of the tangent algebra over $A$. The kernel of $\rho$ is $\{1, -1\}$. The centre of $\Spin(8)$ has four elements, and we write $\omega$ for the central element with $\rho(\omega) = -1$ and $\rho_+(\omega) = 1$; the kernel of $\rho_+$ is $\{1, \omega\}$.

Each gate has a lift to $\Spin(8)$: $\RY_q(t)$ lifts to $\exp(t\, \widetilde{(-iY_q/2)})$, and $\CZ_{ab}$, the rotation by $\pi$ in the plane of its two $-1$ basis vectors, lifts to $\exp(\tilde E)$ with $e^E = \CZ_{ab}$. The product of the lifts is a map $\tilde F$ on $\R^d$ with $\rho \circ \tilde F = F$, and we set $F_+ = \rho_+ \circ \tilde F$.

For an orthonormal basis $l_0, \dots, l_7$ of $S_+$ and an edge $e = \{a, b\}$ with $a < b$, let $G_e(t)$ be the rotation by $t$ in the plane of $l_a$ and $l_b$, from $l_a$ toward $l_b$.

\section{The half-spin form}

\begin{theorem}[half-spin form]\label{thm:form}
There are $\gamma_1, \dots, \gamma_8$ and an orthonormal basis $l_0, \dots, l_7$ of $S_+$ with the following properties.
\begin{enumerate}
\item For each qubit $q$, the lift of $\RY_q(t)$ acts on $S_+$ as $G_e(t)$ for one edge $e$. The lift of each CZ gate permutes $l_0, \dots, l_7$ up to signs.
\item For every three-qubit template of CZ gates and Y rotations,
\[
F_+(x) = K \cdot G_{e_d}(\sigma_d x_d) \cdots G_{e_1}(\sigma_1 x_1)
\]
with a fixed $K \in \SO(S_+)$, and edges $e_k$ and signs $\sigma_k \in \{\pm 1\}$ given by the template. The edges that can occur are the 12 edges of a cube graph on $\{0, \dots, 7\}$.
\item $F$ is onto $\SO(8)$ if and only if $F_+(\T^d) \cup -F_+(\T^d) = \SO(S_+)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Item 1 is a finite computation, done by the script of Section~\ref{sec:code} with the $\gamma_i$ given by eight anticommuting real symmetric strings on four qubits. The generator $-iY_q/2$ is a real antisymmetric matrix that turns four orthogonal planes of $\R^8$ with speed $1/2$. In a half-spin representation such a generator has the eigenvalues $\tfrac{i}{2}(\pm\tfrac12 \pm \tfrac12 \pm \tfrac12 \pm \tfrac12)$ where the number of minus signs has a fixed parity. For even parity these are $\pm i$ once each and $0$ six times, and for odd parity $\pm i/2$ four times each. The script confirms that for the chosen $S_+$ all three generators $s(-iY_q/2)$ are of the first kind, that is, rotations of a single plane with speed 1. It then moves the three planes by the lifts of $\CZ_{01}$, $\CZ_{12}$ and $\CZ_{02}$ until no new plane appears, and finds 12 planes. The script finds 8 orthonormal lines such that each of the 12 planes is spanned by two of them, which gives the basis $l_0, \dots, l_7$ in which the 12 planes are coordinate planes. As edges they form a 3-regular bipartite graph on four plus four vertices, which is the complete bipartite graph minus a perfect matching, that is, a cube graph. The lifts of the CZ gates are signed permutation matrices in this basis.

For item 2, move all CZ lifts to the left. A rotation $k$ preceded by CZ lifts with product $P_k$ becomes $P_k^{-1} G_e(t) P_k$, and since $P_k$ is a signed permutation, this is $G_{e'}(\pm t)$ for another coordinate plane $e'$. Then $K$ is the product of all CZ lifts.

For item 3, let $T = \tilde F(\R^d)$. The shift $x_k \mapsto x_k + 2\pi$ multiplies the lift of $\RY_q$ by $\exp(2\pi\, \widetilde{(-iY_q/2)})$, a central element that $\rho$ maps to $e^{-i\pi Y_q} = -1$ and $\rho_+$ maps to $1$, since on $S_+$ it is a full turn of one plane. It is central, since it lies over the central element $-1$ of $\SO(8)$ and the covering is by a connected group, so it is $\omega$, the same for every $q$, and $T\omega = T$. The shift by $4\pi$ gives $\omega^2$, which lies in $\ker\rho \cap \ker\rho_+ = \{1\}$, so $\tilde F$ is defined on $\T^d$. Now $F$ is onto exactly when $T \cdot \{1, -1\} = \Spin(8)$. The set $T \cdot \{1, -1\}$ is a union of cosets of $\{1, \omega\} = \ker \rho_+$, so it is the whole group exactly when its image under $\rho_+$ is $\SO(S_+)$. The element $-1$ of $\Spin(8)$ is central and is not $\omega$, so $\rho_+(-1)$ is a central element of $\SO(S_+)$ of order 2, which is $-1$. So the image is $F_+(\T^d) \cup -F_+(\T^d)$.
\end{proof}

\section{Universality from reduced words}

For a word $w = (e_1, \dots, e_m)$ of edges let
\[
\operatorname{Im}(w) = \{ G_{e_m}(t_m) \cdots G_{e_1}(t_1) : t \in \R^m \} \subset \SO(S_+).
\]
Let $p_0, \dots, p_7$ be the vertices of a path through all eight vertices, in order, and write the letter $i$ for the edge $\{p_i, p_{i+1}\}$. A word in these letters is also a word in the adjacent transpositions $s_i = (i\ i{+}1)$ of the symmetric group on eight positions. The longest permutation $w_0$, the reversal, has 28 inversions, so its reduced words have 28 letters.

\begin{proposition}\label{prop:reduced}
If a word in the letters $0, \dots, 6$ is a reduced word of $w_0$, then its image is $\SO(S_+)$.
\end{proposition}

\begin{proof}
To simplify notation, work in the coordinates $p_0, \dots, p_7$ and let $R_i(t)$ be the rotation from $p_i$ toward $p_{i+1}$; a change of orientation of a plane is a change of sign of a parameter and does not change images.

\emph{A nested word.} Let $N_1$ be empty and $N_n = N_{n-1}$ followed by $n-2, n-3, \dots, 0$. Then $N_n$ is a reduced word of the reversal of $n$ positions: by induction $N_{n-1}$ reverses the first $n-1$ positions, the letters $n-2, \dots, 0$ then move the entry in position $n-1$ to position $0$, and $N_n$ has $n(n-1)/2$ letters, the number of inversions of the reversal. We show by induction that its image is the rotation group of $\operatorname{span}(p_0, \dots, p_{n-1})$ [5]. A product along $N_n$ is $R_0(t_0) R_1(t_1) \cdots R_{n-2}(t_{n-2})\, M$ with $M$ in the image of $N_{n-1}$, which fixes $p_{n-1}$. The vector $R_0(t_0) \cdots R_{n-2}(t_{n-2}) p_{n-1}$ runs over all unit vectors of the span, in spherical coordinates. So for a rotation $Q$ of the span we choose these angles to map $p_{n-1}$ to $Q p_{n-1}$, and the rest $(R_0 \cdots R_{n-2})^{-1} Q$ fixes $p_{n-1}$ and lies in the image of $N_{n-1}$ by induction.

\emph{Moves keep the image.} If a word is $u\, v\, u'$, its image is $\operatorname{Im}(u') \operatorname{Im}(v) \operatorname{Im}(u)$, so replacing $v$ by a word with the same image keeps the image. For $|i - j| \ge 2$ the rotations $R_i$ and $R_j$ act on disjoint planes and commute, so $(i, j)$ and $(j, i)$ have the same image. The words $(i, i{+}1, i)$ and $(i{+}1, i, i{+}1)$ both have as image the rotation group of $\operatorname{span}(p_i, p_{i+1}, p_{i+2})$: these are the two three-angle parametrizations of the rotations of three-space with the first and last axes equal.

\emph{Word property.} Any two reduced words of the same permutation are connected by these braid and commutation moves [6, 7]. So every reduced word of $w_0$ has the image of $N_8$, which is $\SO(S_+)$.
\end{proof}

\begin{theorem}[a universal circuit]\label{thm:univ}
Take $\RY_0, \RY_1, \RY_2$, then 13 bricks on the qubit pairs
\[
(0,1),\ (1,2),\ (1,2),\ (0,1),\ (0,1),\ (1,2),\ (1,2),\ (0,1),\ (0,1),\ (1,2),\ (1,2),\ (0,1),\ (0,1),
\]
each $\CZ_{ab}$ followed by $\RY_a$ and $\RY_b$, except that the last brick keeps only $\RY_1$. This template has 28 parameters and 13 CZ gates, both minimal by Remark~\ref{rem:min}, and nearest neighbour connectivity, and every element of $\SO(8)$ is $F(x)$ for some $x \in \T^{28}$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:form}, $F_+(x) = K\, C(x)$ with $C(x) = G_{e_{28}}(\sigma_{28} x_{28}) \cdots G_{e_1}(\sigma_1 x_1)$. The script computes the 28 edges: they lie on the 7 edges of the path $l_0, l_1, l_3, l_5, l_7, l_6, l_4, l_2$, a path through all vertices of the cube graph. As adjacent transpositions along this path, the 28 letters multiply to the reversal, which has 28 inversions, so the word is reduced. The angles enter as $\sigma_k x_k$, and $G_e$ has period $2\pi$, so $C(\T^{28})$ is the image of the word, which is $\SO(S_+)$ by Proposition~\ref{prop:reduced}. Then $F_+(\T^{28}) = K\, \SO(S_+) = \SO(S_+)$, and $F$ is onto by Theorem~\ref{thm:form}.
\end{proof}

\begin{remark}[minimal counts]\label{rem:min}
In a circuit of CZ gates and Y rotations, a Y rotation commutes with every CZ gate on other qubits and merges with an earlier Y rotation on its qubit. So a circuit with $c$ CZ gates factors through a torus of dimension at most $3 + 2c$, and its image has measure zero unless $3 + 2c \ge 28$. This gives $c \ge 13$ and at least 28 rotations for a circuit onto $\SO(8)$, the count of [1, Eq.~(A1)].
\end{remark}

\begin{remark}[other templates]\label{rem:other}
Consider the templates of the same shape: three Y rotations, 13 bricks, and one of the 29 rotations left out. The script enumerates those whose word is a reduced word of $w_0$ on a path. There are 8 with CZ gates on $(0,1)$ and $(1,2)$, and 24 if CZ gates on all three pairs are allowed. All 8 nearest neighbour ones take the bricks in pairs. The template of Theorem~\ref{thm:univ} is the only one of them that, like the template of [1], starts with a CZ gate on $(0,1)$ and leaves out a rotation of the last brick.
\end{remark}

\section{The template of [1]}

\begin{theorem}\label{thm:theirs}
For the alternating template of [1]:
\begin{enumerate}
\item The word of Theorem~\ref{thm:form} uses all 8 edges of a cycle through the eight vertices. In particular it is not a word on a path, while a reduced word of $w_0$ on a path uses all 7 edges of that path.
\item At $x_0 = \tfrac{\pi}{4}(5, 7, 0, 0, 7, 6, 3, 1, 3, 0, 6, 0, 3, 5, 6, 6, 2, 7, 6, 7, 6, 3, 6, 0, 0, 5, 1, 2)$ the matrix $J(x_0)$ has entries in $\mathbb{Q}(\sqrt2)$ and rank 27, and for null vectors $J v = 0$, $u^T J = 0$ the value $\kappa = u^T (\partial_v J) v$ is not zero; for unit null vectors $|\kappa| = 0.0452$. The second smallest singular value is $0.170$.
\item Near $x_0$, the critical set $C$ is a smooth hypersurface and $F$ maps it to an embedded submanifold of dimension 27. The template has full rank almost everywhere, the hypothesis of [1, Conjecture 3], and that conjecture does not hold for it.
\end{enumerate}
\end{theorem}

\begin{proof}
Item 1 is computed by the script. A word on a path that misses an edge $\{p_i, p_{i+1}\}$ keeps the positions $\{0, \dots, i\}$ in place as a set, so it is not $w_0$.

For item 2, conjugation by a gate maps a string to a signed string (CZ gates) or to $\cos t$ times the string plus $\pm \sin t$ times another string (rotations), so at $t \in \tfrac{\pi}{4}\mathbb{Z}$ every column of $J$ and of its partial derivatives is a vector over $\mathbb{Q}(\sqrt 2)$. The script computes $J(x_0)$ and $\partial_k J(x_0)$ in exact arithmetic over $\mathbb{Q}(\sqrt 2)$, finds rank 27, null vectors $u, v$ over this field, and $\kappa = -\sqrt 2$ for them.

For item 3, let $g = \det J$. At a matrix of corank one, the adjugate is $c\, v u^T$ with $c \ne 0$, so $dg(w) = \operatorname{tr}(\operatorname{adj} J\ \partial_w J) = c\, u^T (\partial_w J) v$, and $dg(v) = c\kappa \ne 0$. So $C = \{g = 0\}$ is a smooth hypersurface near $x_0$, and $v$ is not tangent to it. Since $\ker dF(x_0) = \ker J(x_0) = \operatorname{span}(v)$, the derivative of $F$ is injective on the tangent space of $C$ at $x_0$. Near $x_0$ on $C$ the rank is exactly 27, the kernel of $J$ is a continuous line field $v(x)$, and $dg_x(v(x)) \ne 0$ by continuity, so injectivity holds on a neighbourhood. So $F$ restricted to $C$ near $x_0$ is an immersion of a 27-dimensional manifold, and a small enough piece is embedded. Finally, $g$ is analytic on the connected torus and not identically zero, since $dg(x_0) \ne 0$, so it vanishes only on a null set and $J$ has full rank almost everywhere.
\end{proof}

This does not decide whether the template of [1] is onto $\SO(8)$; a fold alone allows both answers. The numerics of the next section suggest that it is not.

\section{The SU(8) template of [1]}\label{sec:su8}

The template of [1] for $\SU(8)$ has $\mathrm{RZ}$, $\RY$ and $\mathrm{RZ}$ on each qubit, then 14 bricks on the qubit pairs $(0,1), (1,2), (0,1), \dots$, each $\CZ_{ab}$ followed by $\RY_a$, $\RY_b$, $\mathrm{RZ}_a$ and $\mathrm{RZ}_b$, except that the last brick keeps only the two $\RY$. It has $d = 63 = \dim \SU(8)$ rotations, with $\mathrm{RZ}_q(t) = e^{-itZ_q/2}$. Its derivative matrix $J$ is defined as in Section 2, with the 63 strings other than the identity.

\begin{theorem}\label{thm:su8}
Fix all angles of the SU(8) template of [1] except $x_{36}$, the $\mathrm{RZ}$ on qubit 0 in the 7th brick, at the double precision values listed in the script of [3]. There is $t^*$ in an interval of width $1.4 \cdot 10^{-43}$ around $5.0230182363654284306$ such that the point $x^*$ with $x_{36} = t^*$ is a fold point: $\operatorname{rank} J(x^*) = 62$ and $\kappa \ne 0$. In floating point, $\sigma_{62} = 0.0205$ and $\kappa = -0.0232$ for unit null vectors. So $F(C)$ contains an embedded submanifold of dimension 62, the template has full rank almost everywhere, and [1, Conjecture 3] does not hold for it.
\end{theorem}

\begin{proof}
Write $g = \det J$, and for a fixed index $j$ let $w(x) = \operatorname{adj} J(x)\, e_j$ and $h(x) = \operatorname{tr}(\operatorname{adj} J(x)\, \partial_{w(x)} J(x))$, as functions of $t = x_{36}$.

If $g(t^*) = 0$ and $h(t^*) \ne 0$, then $\operatorname{adj} J(t^*) \ne 0$, so the rank is 62 and $\operatorname{adj} J(t^*) = c\, v u^T$ with $c \ne 0$. Then $w = c\, u_j v$ and $h = c\, u^T (\partial_w J) v = c^2 u_j \kappa$, so $\kappa \ne 0$, and the argument of Theorem~\ref{thm:theirs} applies.

Every column of $J$ has norm 1, and every column of a first or second derivative of $J$ has norm at most 1, since differentiating the action of one rotation maps $\cos t\, Q + \sin t\, R$ to a vector of the same norm and kills commuting strings. By the bound of a determinant through its column norms, the entries of $\operatorname{adj} J$ have modulus at most 1 and those of its derivative along $t$ at most 62, a sum of 62 determinants with one column differentiated. With $|\operatorname{tr}(AB)| \le \max|A_{ik}| \sum |B_{ki}|$ and $\sum |B_{ki}| \le d^{3/2}$ for columns of norm at most 1, the product rule gives $|h'(t)| \le 125\, d^{5/2}$ for every $t$.

The script finds $a$ and $b = a + 1.4 \cdot 10^{-43}$ such that, in interval arithmetic at 160 digits, $g(a)$ and $g(b)$ have opposite signs and $|h(a)| \ge 2.1 \cdot 10^{-33} > (b - a) \cdot 125\, d^3$. So $h$ has no zero on $[a, b]$ and $g$ has one, which is a fold point. Since $g$ changes sign, it is not identically zero, and $J$ has full rank almost everywhere.
\end{proof}

At a fold point of a template with $d = \dim G$, let $W = \sum_w u_w P_w$ for the unit left null vector $u$, and $U_\varepsilon = e^{-i\varepsilon W/2} F(x^*)$. For $\varepsilon\kappa < 0$ and small $|\varepsilon|$, the loss for $U_\varepsilon$ has a strict local minimum within $O(|\varepsilon|^3)$ of $x^*$, with value $\varepsilon^2/8 + O(\varepsilon^4)$, and it is spurious when $F(x^*)$ has a regular preimage [3, Theorem 2]. In double precision, at the point $x_0$ nearest to $x^*$, least squares from the first random start finds a preimage $x_1$ of $F(x_0)$ with smallest singular value $0.021$ of $J(x_1)$. For $\varepsilon = 10^{-3}$ and $10^{-4}$ on the trap side, the script finds the local minimum at loss $\varepsilon^2/8$ to within $10^{-5}$ relative, with smallest second-derivative eigenvalue $|\varepsilon\kappa|/4$ to within one percent, while a parameter near $x_1$ reaches loss below $10^{-14}$. So the SU(8) template of [1] has compilation targets with spurious strict local minima.

\section{Compilation}\label{sec:compile}

The proof of Theorem~\ref{thm:univ} gives a compiler for the paired template.
\begin{enumerate}
\item Write the target as $U = e^A$ with $A$ real antisymmetric, from the real block-diagonal form of $U$, and set $U_+ = e^{s(A)}$, an element of $\SO(S_+)$ over $U$.
\item Write $K^{-1} U_+$ in the coordinates $p_0, \dots, p_7$ along the nested word $N_8$: for $n = 8, 7, \dots, 2$ choose $n-1$ angles in closed form that map $p_{n-1}$ to the last column, and divide them off.
\item Turn $N_8$ into the word of the template by commutation and braid moves, letter by letter from the left: to make $s$ the first letter of a reduced word when some reduced word of the same permutation starts with $s$, first make $s$ the first letter of the rest after the current first letter $t$, then commute, or for $|s - t| = 1$ also make $t$ the third letter and apply the braid move. Here first means first in time. The recursion can proceed because, when $s$ and $t$ both start reduced words of a permutation, it has a reduced word that starts with $t, s$ for $|s-t| \ge 2$, and with $t, s, t$ for $|s - t| = 1$ [6, 7]. Each braid move keeps the product and recomputes three angles in closed form from a $3 \times 3$ rotation.
\item Read off $x_k = \pm t_k$ with the signs of the template. Then $F(x) = \pm U$; if it is $-U$, add $2\pi$ to one angle.
\end{enumerate}
The script runs this on 235 targets: the ten targets of [1], the identity, $-1$, a diagonal matrix with two entries $-1$, a product of two CZ gates, 20 values of the template at angles in $\tfrac{\pi}{2}\mathbb{Z}$, the fold value of Theorem~\ref{thm:theirs}, and 200 uniformly random targets. The largest entrywise error $|F(x) - U|$ is $1.4 \cdot 10^{-13}$.

\paragraph{The targets of [1].} The script samples the ten $\SO(8)$ targets of [1] as its code does and compiles them by least squares with analytic derivatives from random starts. Table~\ref{tab:targets} gives the results. The hard targets are the same three as in [1], by the costs stored in its code repository (files \texttt{manuscript/IVB\_figs\_3\_4\_9\_10/data/SO\_n-3\_*} of \url{https://github.com/XanaduAI/unicirc}).

\begin{table}[h]
\centering
\begin{tabular}{p{3.2cm}p{4.6cm}p{6.2cm}}
\toprule
Template & Targets 0, 2, 3, 6 to 9 & Targets 1, 4, 5 \\
\midrule
Alternating [1] & loss below $10^{-22}$ within 20 starts & best loss $1.2 \cdot 10^{-4}$, $3.8 \cdot 10^{-3}$, $1.5 \cdot 10^{-3}$ after 120 starts each \\
Paired (Theorem~\ref{thm:univ}) & loss below $10^{-22}$ at the first start & loss below $10^{-22}$ at the first start \\
\bottomrule
\end{tabular}
\caption{Least squares on the ten $\SO(8)$ targets of [1].}\label{tab:targets}
\end{table}

At the best points for the three hard targets, $J$ has one singular value below $10^{-8}$ and the next one above $0.08$, and $|\kappa|$ is between $0.069$ and $0.093$ for unit null vectors, which is consistent with fold points nearby. The residual, measured by the logarithm of $U F(x)^T$, is parallel to the missed direction $u$ to six digits; to first order this is what stationarity requires. This is what one expects if these targets are outside the image of the template of [1], beyond a fold, but it is not a proof. For the paired template, 100 further uniform targets also reach loss below $10^{-21}$ from the first start.

\section{Scope}

Triality is special to $\SO(8)$, so the method covers three qubits and the group $\SO(8)$. The universality of the templates of [1] for $\SO(16)$, $\SO(32)$, for $\SU(2^n)$ and for the symplectic groups is not treated here; for the SU(8) template, Theorem~\ref{thm:su8} concerns only its critical values. That the $\SO(8)$ template of [1] misses the three targets is a numerical observation, and the regular preimage in Section~\ref{sec:su8} is found numerically.

\section*{Use of AI}

The results, the proofs, the scripts and this text were developed with Claude Opus 5.5 (Anthropic), under the direction of the author.

\section*{Code}\label{sec:code}

The script \texttt{so8\_check.py} checks Theorems~\ref{thm:form} to \ref{thm:theirs} and Remark~\ref{rem:other} and runs both compilation experiments in about two minutes with numpy and scipy. It is at \url{https://github.com/ssenge/LAIF}, folder \texttt{so8-universal-circuit}. The script \texttt{brickwall\_check.py} of Section~\ref{sec:su8}, in folder \texttt{pqc-fold-traps}, certifies Theorem~\ref{thm:su8} and checks the local minima in about one minute with numpy, scipy and mpmath.

\section*{References}

\begin{enumerate}
\item[{[1]}] D. Wierichs, K. Kottmann, N. Killoran. Unitary synthesis with optimal brick wall circuits. arXiv:2511.16736 (2025).
\item[{[2]}] The Omega Institute. trureturing, issue \#15435 and pull request \#15606, \url{https://github.com/the-omega-institute/trureturing} (11 October 2026).
\item[{[3]}] S. Senge. Spurious local minima at fold points of parametrized quantum circuits. \url{https://github.com/ssenge/LAIF}, folder \texttt{pqc-fold-traps} (2026).
\item[{[4]}] \'E. Cartan. Le principe de dualit\'e et la th\'eorie des groupes simples et semi-simples. Bulletin des Sciences Math\'ematiques 49, 361-374 (1925).
\item[{[5]}] A. Hurwitz. \"Uber die Erzeugung der Invarianten durch Integration. Nachrichten der Gesellschaft der Wissenschaften zu G\"ottingen, Mathematisch-Physikalische Klasse, 71-90 (1897).
\item[{[6]}] H. Matsumoto. G\'en\'erateurs et relations des groupes de Weyl g\'en\'eralis\'es. Comptes Rendus de l'Acad\'emie des Sciences Paris 258, 3419-3422 (1964).
\item[{[7]}] J. Tits. Le probl\`eme des mots dans les groupes de Coxeter. Symposia Mathematica 1, 175-185 (1969).
\end{enumerate}

\end{document}